\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Invertibility and partial indices of Toeplitz operators of finite interval type with trinomial symbols},
  pdfauthor={Ren Hu},
  pdfkeywords={Toeplitz operator, almost periodic factorization, partial indices, interval exchange}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\AP}{\mathrm{AP}}
\newcommand{\APP}{\mathrm{APP}}
\newcommand{\dL}{\delta_{\mathrm L}}
\newcommand{\dR}{\delta_{\mathrm R}}
\newcommand{\Free}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cG}{\mathcal G}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\paperdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareMathOperator{\diag}{diag}

\title[Invertibility and partial indices of Toeplitz operators]
  {Invertibility and partial indices of Toeplitz operators of finite interval type with trinomial symbols}

\author[Ren Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
  Great Bay University, University Road No. 16, Dongguan 523000, China}
\address[Ren Hu]{Tsinghua Shenzhen International Graduate School,
  Tsinghua University, Xili University Town, Nanshan District,
  Shenzhen 518055, Guangdong, China}
\email{\href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}}

\date{}

\begin{document}

\begin{abstract}
C\^amara, Diogo and Spitkovsky conjectured that the arithmetic condition obtained by their table method is sufficient for invertibility of Toeplitz operators of finite interval type with a trinomial off the diagonal. We prove the conjecture and identify the two partial indices throughout the proposed parameter range. The two minima in the test measure how far a starting point can move in either direction without changing its first return time and displacement under an irrational rotation. The smaller distance $d$ gives the indices $-d,d$. We construct the factors directly on the original frequency axis. For $d>0$, a single orbit supplies the column of index $-d$, and two single-frequency equations on an enlarged interval supply a complementary column. The construction also gives the canonical factors when $d=0$. A formal verification of the main results in Lean is also provided.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A triangular matrix with reciprocal exponentials on the diagonal has determinant one. Its two partial indices therefore sum to zero whenever an almost periodic factorization exists. The question of invertibility is whether both indices vanish. For a class of symbols with three frequencies in the off-diagonal entry, C\^amara, Diogo and Spitkovsky \cite{CDS} obtained a necessary condition by constructing a solution of the associated Riemann--Hilbert problem. They asked whether this condition is sufficient \cite[Remark~5.6]{CDS}.

We answer this question in the affirmative. The arithmetic test in \cite{CDS} stops at the first row of a table for which a certain open interval contains no integer. We show that this row records the first time a point of a circle returns to a closed arc. In the interior of the parameter range, invertibility is equivalent to landing at one of the endpoints. If the point lands in the interior, the return map tells us both how to compute the indices and how to construct the factors.

\subsection{The symbol and the arithmetic test}

Write $e_s(t)=\exp(ist)$ for $s,t\in\R$. For $1<p<\infty$, we use the boundary realization of $H^p_\pm$ in $L^p(\R)$ with distributional Fourier support in the corresponding closed half-line. Write $P_+$ for the projection onto $H^p_+$ along $H^p_-$. Appendix~\ref{sec:formal} describes this realization and the boundedness of $P_+$. We use the same notation for the componentwise projection. Consider
\begin{equation}\label{eq:symbol}
 G=\begin{pmatrix}e_{-\lambda}&0\\ g&e_\lambda\end{pmatrix},
 \qquad g=c e_{-\sigma}+b e_\mu+a e_\alpha,\qquad
 T_G f=P_+(Gf),\quad f\in(H^p_+)^2 .
\end{equation}
The coefficients $a,b,c$ are arbitrary nonzero complex numbers. We impose the hypotheses of \cite[(3.5)--(3.7), (4.1)--(4.2)]{CDS}.
\begin{equation}\label{eq:domain}
 \begin{gathered}
 0<\sigma,\alpha<\lambda,\qquad 0\le\mu<\alpha,\qquad
 \sigma+\alpha\ge\lambda,\\
 (\mu,\sigma+\alpha-\lambda)\ne(0,0),\qquad
 x=\sigma+\mu,\quad y=\alpha-\mu,\quad x/y\notin\Q .
 \end{gathered}
\end{equation}
In particular, $x$ and $y$ are the two successive gaps in the spectrum of $g$. We shall use the lengths
\begin{equation}\label{eq:lengths}
 L=x+y,\qquad h=\mu,\qquad \gamma=L-\lambda,\qquad
 q=h+\gamma=x+\alpha-\lambda .
\end{equation}
Thus $0<q<x<L$, $\sigma=x-h>\gamma$ and $L-q=\lambda-h$. Either $h$ or $\gamma$ may vanish.

Let $F(t)=\floor{t}$ and $F_{<}(t)=\lceil t\rceil-1$. The latter is the greatest integer \emph{strictly} less than $t$. In the notation of \cite[(4.7)--(4.10)]{CDS}, put
\begin{align}
 N&=\min\left\{j\in\Z_{\ge0}:
 F\left(\frac{\alpha+jy}{x}\right)
 =F_{<}\left(\frac{\lambda+jy}{x}\right)\right\},\label{eq:N}\\
 S_l&=F\left(\frac{\lambda+ly}{x}\right)\quad(0\le l<N),
 \qquad S_N=F\left(\frac{\alpha+Ny}{x}\right).\label{eq:S}
\end{align}
Equivalently, $N$ is the least $j\ge0$ for which $(\alpha+jy,\lambda+jy)$ contains no multiple of $x$. Indeed, the interval has length $\lambda-\alpha<x$. Such a $j$ exists by density of the fractional parts of $(\alpha+jy)/x$. At an earlier row the unique multiple lies strictly inside the interval. Writing
\begin{equation}\label{eq:w}
 w_l=S_lx-ly,\qquad r=x+w_N-\lambda ,
\end{equation}
we obtain
\begin{equation}\label{eq:bounds}
 \alpha<w_l<\lambda\quad(0\le l<N),\qquad
 \lambda-x\le w_N\le\alpha,\qquad 0\le r\le q .
\end{equation}

We evaluate \emph{both} expressions in \cite[(5.1)--(5.2)]{CDS} for the same parameters. In the notation above they are
\begin{align}
 \dL&=\min\bigl(\{\gamma,r\}\cup\{w_l-\alpha:0\le l<N\}\bigr),\label{eq:dL}\\
 \dR&=\min\bigl(\{h,q-r\}\cup\{\lambda-w_l:0\le l<N\}\bigr).\label{eq:dR}
\end{align}
For $N=0$ the sets indexed by $l<N$ are empty. The prescription in \cite{CDS} uses \eqref{eq:dL} when $r\le h$ and \eqref{eq:dR} when $r\ge h$. Our subscripts refer to the left and right ends of an interval identified in Section~\ref{sec:arithmetic}.

\subsection{Main result}

Denote by $\APP^\pm$ the algebras of finite exponential sums with frequencies in $[0,\infty)$ and $(-\infty,0]$, respectively, and by $\AP^\pm$ their uniform closures. We use the right factorization convention
\begin{equation}\label{eq:right}
 G=G_-\diag(e_{\kappa_1},e_{\kappa_2})G_+,
 \qquad G_\pm,G_\pm^{-1}\in(\AP^\pm)^{2\times2}.
\end{equation}
The real numbers $\kappa_1,\kappa_2$ are the partial $\AP$ indices, unique up to order. A factorization is canonical if both are zero. An $\APP$ factorization has the factors and their inverses in the corresponding polynomial algebras.

\begin{theorem}\label{thm:main}
Under \eqref{eq:domain}, the two numbers in \eqref{eq:dL}--\eqref{eq:dR} satisfy
\begin{equation}\label{eq:balance}
 \dL-\dR=r-h .
\end{equation}
Consequently the selection rule in \cite[(5.1)--(5.4)]{CDS} gives
\begin{equation}\label{eq:d}
 d:=\min\{\dL,\dR\}
   =\begin{cases}
       \dL,&r\le h,\\
       \dR,&r\ge h .
     \end{cases}
\end{equation}
There exist $\Phi_\pm,\Phi_\pm^{-1}\in(\APP^\pm)^{2\times2}$ with $\det\Phi_\pm=1$ such that
\begin{equation}\label{eq:main-factor}
 G=\Phi_-\diag(e_{-d},e_d)\Phi_+^{-1}.
\end{equation}
The ordered partial indices in every right $\AP$ factorization are $-d,d$.
The following conditions are equivalent.
\begin{enumerate}
\item[\normalfont (i)] $T_G$ is invertible on $(H^p_+)^2$ for some $1<p<\infty$.
\item[\normalfont (ii)] $T_G$ is invertible on $(H^p_+)^2$ for every $1<p<\infty$.
\item[\normalfont (iii)] $G$ admits a canonical $\APP$ factorization.
\item[\normalfont (iv)] $d=0$.
\item[\normalfont (v)] At least one of the four equalities below holds.
\begin{equation}\label{eq:four}
 \begin{gathered}
 x+y=\lambda,\qquad y=\alpha,\\
 (S_N+1)x-Ny=\lambda,\qquad S_Nx-Ny=\alpha .
 \end{gathered}
\end{equation}
\end{enumerate}
\end{theorem}

By \eqref{eq:bounds}, none of the terms indexed by $l<N$ in \eqref{eq:dL}--\eqref{eq:dR} can vanish. Thus \eqref{eq:four} is precisely the zero condition of \cite[Corollary~5.2]{CDS}. In the case $h,\gamma>0$ the last two equalities say that $r$ is an endpoint of $[0,q]$. No further inequalities are required in either case. In particular, this removes the additional hypotheses in \cite[(5.6), (5.8)]{CDS}. Section~\ref{sec:examples} gives examples outside those hypotheses.

\subsection{Relation to earlier results}

Quint, Rodman and Spitkovsky \cite[Theorem~4.4]{QRS} gave a recursion and an invertibility test when $\mu>0$ and $\sigma+\alpha>\lambda$. In their convention the positive factor is on the left. Their symbol is $G^{-1}$ on taking $(\nu,\mu,\delta)=(\sigma,h,\alpha)$ and changing the signs of the three coefficients. For the recursive computation of the index values see B\"ottcher, Karlovich and Spitkovsky \cite[Theorem~15.10]{BKS}. Polynomial factorability throughout \eqref{eq:domain} is recorded in \cite[pp.~1152 and 1163]{CDS}. Our question is whether the two minima from the original table already give the indices. We use the same rotation to compute these minima and to construct the factors, without recursively changing the matrix symbol.

C\^amara, Diogo and Spitkovsky approached the problem through the Bohr--Fourier spectra of solutions of
\begin{equation}\label{eq:jump}
 G\phi_+=\phi_-,\qquad \phi_\pm\in(H^\infty_\pm)^2 .
\end{equation}
Their table method gives the selected quantity in \eqref{eq:d} as the nonnegative partial index under corona conditions on two specified pairs of functions \cite[Theorem~5.1]{CDS}. Each condition requires the sum of the moduli of the two functions to be bounded away from zero in the corresponding half-plane. They proved sufficiency of the zero condition in several cases, including a detailed classification under $\alpha>2\lambda/3$ and $\lambda/2\le x\le\lambda$ \cite[Theorem~5.5 and Corollary~6.4]{CDS}. Theorem~\ref{thm:main} identifies the selected quantity throughout \eqref{eq:domain} without assuming the corona conditions.

For $x\ge\lambda$ we have $h>0$, $N=S_N=0$ and $d=x-\lambda$. This agrees with the spectral gap formula of C\^amara, Diogo, Karlovich and Spitkovsky \cite[Theorem~5.4]{CDKS}, which gives $\min\{\lambda,h,\sigma,x-\lambda\}$ here. For $x<\lambda$ and $h,\gamma>0$, the gap between the nearest negative and positive frequencies is too small for that theorem. The outer span $\sigma+\alpha>\lambda$ also rules out the higher levels in \cite[Theorem~5.1(ii)]{CDKS}. For the cases $h=0$ and $\gamma=0$, respectively, we refer to \cite{CSM,KS} and the discussion in \cite[Section~2]{CDS}.

\subsection{The role of the return map}

On the Fourier side, the equations on an interval of length $\lambda$ couple consecutive points of a rotation on a circle of length $L$. We cut the orbits at their visits to an interval of length $q$. Each resulting finite chain has a possible boundary condition at either end. A chain with neither condition contributes one free value to the kernel. In coordinates on the return interval, the two boundaries are $\gamma$ and $h=q-\gamma$.

The first return map sends each of its return intervals to the reflected interval. Only an interval straddling $\gamma$ can contribute free values. The distances from $\gamma$ to its endpoints are $\dL$ and $\dR$, and the free values occupy a set of length $d$. The leftmost free chain for $d>0$ yields one column of the factorization. Extending the input interval by $d$ and deleting the first $d$ units of the output interval supplies the other column.

Sections~\ref{sec:chains} and \ref{sec:arithmetic} establish the criterion on $H^2_+$. Section~\ref{sec:factors} constructs \eqref{eq:main-factor} for both zero and nonzero indices. Section~\ref{sec:indices} proves uniqueness, gives the inverse for $d=0$, and identifies the precise shift at which the kernel disappears for every $1<p<\infty$.

\section{The finite interval equation and its boundary conditions}\label{sec:chains}

\subsection{Elimination of the high frequencies}

The relation between finite interval convolution and triangular matrix symbols is classical \cite{BKS}. For the exponential inner function $e_\lambda$, the equivalence of invertibility for the truncated Toeplitz operator and the matrix operator follows from \cite[Theorems~2.3 and 2.4]{CP}. We give the elimination explicitly to keep track of the boundary conditions.

Use the Fourier transform
\[
 \widehat F(\xi)=(2\pi)^{-1/2}\int_\R F(t)e^{-it\xi}\,dt .
\]
It identifies $H^2_+$ with $L^2(0,\infty)$. All functions on intervals are extended by zero. Write
\begin{equation}\label{eq:translations}
 (\cG u)(\xi)=c\,u(\xi+\sigma)+b\,u(\xi-h)+a\,u(\xi-\alpha).
\end{equation}
For $u\in L^2(0,\lambda)$ put $Au=(\cG u)|_{[0,\lambda)}$. We use half-open intervals throughout, since we shall also apply the equations pointwise to finite sets of frequencies.

\begin{lemma}\label{lem:eliminate}
$T_G$ is invertible on $(H^2_+)^2$ if and only if $A$ is invertible on $L^2(0,\lambda)$. Taking the Fourier transform of the first component identifies $\ker T_G$ with $\ker A$.
\end{lemma}

\begin{proof}
Let $(u,v)$ and $(F_1,F_2)$ denote the Fourier transforms of the unknown and the data, respectively. The first equation gives $u(\xi+\lambda)=F_1(\xi)$ for $\xi\ge0$. Thus $u=u_0+w$, where $u_0$ vanishes outside $[0,\lambda)$ and $w(\xi)=F_1(\xi-\lambda)$ with the stated zero extension. The second equation becomes
\begin{align}
 Au_0&=(F_2-\cG w)|_{[0,\lambda)},\label{eq:low}\\
 v(\xi)&=(F_2-\cG u)(\xi+\lambda),\quad \xi\ge0 .\label{eq:recover}
\end{align}
If $A$ is invertible these formulas give a bounded inverse of $T_G$. Conversely, taking $F_1=0$ and allowing $F_2$ to be arbitrary on $[0,\lambda)$ shows that surjectivity of $T_G$ implies surjectivity of $A$. With zero data, $w=0$ and \eqref{eq:recover} gives the unique second component for each $u_0\in\ker A$.
\end{proof}

\subsection{One rotation and two boundary sets}

Let $R$ be rotation by $x$ on $\R/L\Z$, represented on $[0,L)$. The two possible formulas for $R$ are
\[
 Rs=\begin{cases}s+x,&0\le s<y,\\ s-y,&y\le s<L.\end{cases}
\]
Partition the circle into
\[
 M=[0,\lambda-h),\qquad H=[\lambda-h,\lambda),\qquad
 E=[\lambda,L).
\]
The values of $u$ on $E$ are zero. Set
\[
 D=H\cup E=[L-q,L),\qquad B=[L-h,L)\subset D .
\]
We use $s$ for the circle coordinate and $z$ for the coordinate in $D$ given by $\iota(z)=L-q+z$, $0\le z<q$. In the latter coordinate the sets $H,E,B$ become
\begin{equation}\label{eq:sets}
 H_0=[0,h),\qquad E_0=[h,q),\qquad B_0=[\gamma,q).
\end{equation}

Write $Au=f$ and substitute $s=\xi-h$ in \eqref{eq:translations}. For $s\in M$ this gives
\begin{equation}\label{eq:internal}
 b\,u(s)+a_s u(Rs)=f(s+h),\qquad
 a_s=\begin{cases}c,&s<y,\\a,&s\ge y.\end{cases}
\end{equation}
Indeed, $s+x$ and $s-y$ differ by $L$, and only the representative in $[0,L)$ can contribute. For $-h\le s<0$, both $s$ and $s-y$ are negative, whereas $\sigma\le s+x<L$. Hence
\begin{equation}\label{eq:initial}
 c\,u(s+x)=f(s+h),\qquad -h\le s<0 .
\end{equation}
Modulo $L$, the points $s$ in \eqref{eq:initial} form $B$. If $s+x\in E$, then the left hand side is zero. This occurs on a set of positive length when $x>\lambda$.

For $0\le z<q$, let
\[
 \tau(z)=\min\{j\ge1:R^j\iota(z)\in D\},\qquad
 Tz=\iota^{-1}(R^{\tau(z)}\iota(z)).
\]
Since $x/L$ is irrational, every forward and backward orbit meets the interior of $D$. The open sets $R^{-j}(\operatorname{int}D)$, $j\ge1$, cover the circle. A finite subcover gives a uniform bound on $\tau$ for these fixed parameters. The same argument applies to backward returns. Each circle point has a unique most recent visit to $D$ at a strictly earlier time. Consequently the chains
\begin{equation}\label{eq:chain}
 s_1=R\iota(z),\quad s_2=R^2\iota(z),\quad\ldots,\quad
 s_k=R^k\iota(z)=\iota(Tz),\qquad k=\tau(z),
\end{equation}
partition the circle. The first $k-1$ points are in $M$. The last point is in $D$. The map $T$ is a bijection and preserves length, as follows by partitioning according to the return time.

\begin{proposition}\label{prop:chains}
Let
\begin{equation}\label{eq:free}
 \Free=\{z\in[0,\gamma): Tz<h\}.
\end{equation}
The kernel of $A$ is isomorphic to $L^2(\Free)$ by restriction to the first values $u(s_1)$ of the chains indexed by $\Free$. The operator $A$ is invertible if and only if
\begin{equation}\label{eq:match}
 T(B_0)=H_0\quad\text{up to sets of measure zero}.
\end{equation}
\end{proposition}

\begin{proof}
Fix the chain \eqref{eq:chain} and put $u_j=u(s_j)$. Its interior equations are
\[
 b u_j+a_{s_j}u_{j+1}=f(s_j+h),\qquad 1\le j<k .
\]
When $z\in B_0$, \eqref{eq:initial} prescribes $c u_1=f(z-\gamma)$. When $Tz\in E_0$, the zero extension prescribes $u_k=0$. These conditions account for every row and every prescribed zero. The four possibilities are
\[
\begin{array}{c|cc}
 &Tz\in H_0&Tz\in E_0\\ \hline
 z\in B_0&\text{forward substitution}&\text{one compatibility condition}\\
 z\notin B_0&\text{one free value}&\text{backward substitution}.
\end{array}
\]
This includes $k=1$, when there is no interior equation. In the homogeneous problem each free initial value determines the whole chain, and a zero anywhere on a chain forces all its values to vanish.

For clarity, the passage from these finite systems to $L^2$ involves only a finite partition. Cut $[0,q)$ at the preimages, up to the return time bound, of the endpoints of $M,H,E,B$ and of the point $y$. On each piece, $k$ and all coefficients are fixed and every $s_j$ is a translate of $z$. If needed we also cut at a wrap around $0$. The norms of forward and backward substitution are uniformly bounded because the chain lengths are bounded and $abc\ne0$. The same is true of propagation from a free initial value. Summing the squared norms over the pieces and using \eqref{eq:chain} gives the claimed bounded identification of the kernel, with bounded inverse.

If \eqref{eq:match} holds, almost every chain has exactly one boundary condition. The same estimates give a bounded inverse for arbitrary data. If it fails, $|B_0|=|H_0|=h$ and preservation of length imply $|H_0\setminus T(B_0)|>0$. Its preimage is $\Free$, so the kernel is nonzero.
\end{proof}

\begin{remark}\label{rem:pointwise}
Every set in this partition can be taken to be a finite union of left-closed, right-open intervals. This follows by taking intersections and differences of translates of such intervals, with the same convention at the cut of the circle. Images under $T$ have the same property. Hence \eqref{eq:match}, when true almost everywhere, holds pointwise. The substitution formulas then solve the equations also for finitely supported functions on $[0,\lambda)$, with no identification modulo null sets. Each nonzero datum involves just one finite chain. We will use this observation to construct polynomial factors.
\end{remark}

\section{The arithmetic of the first return}\label{sec:arithmetic}

\subsection{Reflection of the return intervals}

The first return of an irrational rotation to an interval is an exchange of two intervals or an exchange of three intervals in reverse order \cite[Proposition~2.3]{MP}. We give a short proof of the reflection property that we need. The partition used here keeps track of the return time and the displacement. The coefficients in \eqref{eq:internal} may require the finer partition of Proposition~\ref{prop:chains}.

\begin{lemma}\label{lem:mirror}
Fix a positive integer $k$ and $w=kx-mL$ with $m\in\Z$. Consider the set of $z$ for which $z,z+w\in(0,q)$ and
\[
 z+jx\notin[0,q]+L\Z\qquad(1\le j<k).
\]
If nonempty, this set is an open interval $I=(u,v)$ and
\begin{equation}\label{eq:mirror}
 T(I)=(q-v,q-u),\qquad Tz=z+q-u-v\quad(z\in I).
\end{equation}
These intervals cover $[0,q)$ except for finitely many endpoints.
\end{lemma}

\begin{proof}
In the coordinate obtained by subtracting $L-q$ on the entire circle, the return interval is $[0,q)$. For a fixed $j<k$, $j\ge1$, the excluded intervals are
\[
 [-jx+nL,q-jx+nL],\qquad n\in\Z .
\]
Each has length $q$, so its intersection with $(0,q)$ can only remove an end portion or the whole interval. Intersecting what remains with $(-w,q-w)$ proves the interval assertion. The uniform return time bound leaves only finitely many relevant $k,m$. The omitted points are among the finitely many preimages of the endpoints up to this bound.

Reverse the path from $z$ to $z+w$ and reflect each point by $s\mapsto q-s$ modulo $L$. Each step again adds $x$. The reflected path starts at $q-z-w$, ends at $q-z$ and avoids the closed return interval at all intermediate times. Thus $z\mapsto q-w-z$ takes $I$ onto itself. It follows that $u+v=q-w$, which proves \eqref{eq:mirror}.
\end{proof}

\begin{corollary}\label{cor:cut}
If $\gamma$ is a partition endpoint, then \eqref{eq:match} holds. If $u<\gamma<v$ for a return interval $(u,v)$, then, up to endpoints,
\begin{equation}\label{eq:free-length}
 \Free=(u,u+\min\{\gamma-u,v-\gamma\}).
\end{equation}
\end{corollary}
\begin{proof}
A return interval entirely to the left of $\gamma$ has image to the right of $q-\gamma=h$, and an interval to its right has image to the left of $h$. On the sole interval straddling $\gamma$, the two inequalities in \eqref{eq:free} reduce to $z<\gamma$ and $z<u+v-\gamma$.
\end{proof}

\subsection{Reading the orbit from the table}

There are two endpoint conventions in the argument. The half-open interval assigns each frequency to a unique chain. The arithmetic test stops as soon as the orbit meets the \emph{closed} interval, including its right endpoint. For the latter test we regard $[0,q]$ as a closed arc on the circle. Its endpoints are distinct since $q<L$.

\begin{lemma}\label{lem:table}
Starting at $\gamma$ in return coordinates, the first positive time at which the orbit meets $[0,q]$ is
\begin{equation}\label{eq:time}
 K=S_N+N+1 .
\end{equation}
The point reached is $r$ of \eqref{eq:w}. The set in Lemma~\ref{lem:mirror} with time $K$ and displacement $r-\gamma$ is
\begin{equation}\label{eq:interval}
 I_*=(\gamma-\dL,\gamma+\dR).
\end{equation}
If it is empty, then $\gamma h=0$ and $r=h$.
\end{lemma}

\begin{proof}
Measure displacements from the initial point $\gamma$. In this coordinate the closed return arc has a lift $[-\gamma,h]$ and the complementary arc is $(h,\lambda)$, since $L-\gamma=\lambda$. Put $S_{-1}=1$. List the numbers
\begin{equation}\label{eq:rows}
 jx-ly,\qquad l=0,\ldots,N,\qquad S_{l-1}\le j\le S_l,
\end{equation}
in order of increasing $l$ and, within each row, increasing $j$. If $N=S_N=0$ the list is empty. Otherwise it begins with $x$. Indeed, for $N>0$ we have $S_0\ge1$ by \eqref{eq:bounds}, and the row endpoints $S_l$ are nondecreasing. For the last step this follows from
\[
 S_{N-1}x<\lambda+(N-1)y<\lambda+Ny
\]
and the strict integer part in \eqref{eq:N}. There are $S_N+N$ entries. Within a row each step adds $x$, and at a row change it subtracts $y$, which is the same rotation modulo $L$.

Every entry is in $(h,\lambda)$. The first entry is greater than $h$ because $x-h=\sigma>0$. Each subsequent row starts at $w_{l-1}-y>\alpha-y=h$. The last entry of a row is $w_l$, which is strictly below $\lambda$ by \eqref{eq:bounds}, including the last row. One further step, taken as subtraction of $y$, gives
\begin{equation}\label{eq:last}
 w_*=S_Nx-(N+1)y=r-\gamma\in[-\gamma,h].
\end{equation}
When the list is empty the very first step is $-y$, also given by \eqref{eq:last}. This proves the assertions about $K$ and $r$.

Now move the starting point from $\gamma$ to $\gamma+\eta$. For the initial and final points to be interior, with displacement $w_*$, we need
\begin{equation}\label{eq:ends}
 -\gamma<\eta<h,\qquad -r<\eta<q-r .
\end{equation}
For an intermediate entry $v$ in \eqref{eq:rows} we need
\begin{equation}\label{eq:avoid}
 h-v<\eta<\lambda-v .
\end{equation}
To see that the same lift suffices, note that $\eta\in(-\gamma,h)$ and $v\in(h,\lambda)$. Thus $v+\eta$ cannot reach the adjacent copies of $(h,\lambda)$, whose nearest endpoints are $-\gamma$ and $L+h$.

The tightest lower bound in \eqref{eq:avoid} on each row comes from its first entry. For the first row, when present, the distance to the left boundary is $x-h=\sigma>\gamma$, so \eqref{eq:ends} already imposes the stronger restriction. For row $l\ge1$ this distance is
\[
 (w_{l-1}-y)-h=w_{l-1}-\alpha .
\]
The tightest upper bounds come from the last entries and give the distances $\lambda-w_l$ to the right. The last row contributes no further restriction, since
\[
 \lambda-w_N>\alpha-w_N=q-r .
\]
Intersecting all the inequalities yields $-\dL<\eta<\dR$. This proves \eqref{eq:interval}.

All intermediate bounds have positive distances from zero. As $q=\gamma+h>0$, both minima can vanish together only when $\gamma=0$ and $r=q$, or when $h=0$ and $r=0$. In either case $r=h$. The path then goes from one endpoint of the closed arc to the other.
\end{proof}

\begin{proposition}\label{prop:H2}
Identity \eqref{eq:balance} holds, $|\Free|=d$, and $T_G$ is invertible on $(H^2_+)^2$ if and only if $d=0$.
\end{proposition}
\begin{proof}
If $I_*$ is empty, Lemma~\ref{lem:table} gives $\dL=\dR=0$ and $r=h$. In this case $B_0=H_0$ is either empty or the entire return interval, so \eqref{eq:match} holds.

Otherwise apply Lemma~\ref{lem:mirror} to $I_*$. Its displacement satisfies
\[
 r-\gamma=q-(\gamma-\dL)-(\gamma+\dR).
\]
This gives \eqref{eq:balance} even when $\gamma$ is an endpoint of $I_*$. In particular, when $r=q$ the formula uses the left limit on $I_*$ and makes no assertion that $T\gamma=q$. By Corollary~\ref{cor:cut}, the free set has length $\min\{\dL,\dR\}$, with length zero at a partition endpoint. The invertibility assertion follows from Proposition~\ref{prop:chains} and Lemma~\ref{lem:eliminate}.
\end{proof}

\section{A finite construction of both factors}\label{sec:factors}

We now construct a right $\APP$ factorization for every $d$ in Theorem~\ref{thm:main}. We first move each of the two boundary conditions by $d$ so that every chain becomes solvable. This gives two candidate columns of index $d$. When $d>0$, the leftmost free chain of the original problem supplies a column of index $-d$, and one of the two candidates completes the factorization.

\subsection{Columns with a prescribed index}

For a finite exponential sum $u$, write $u_\xi$ for its coefficient at $\xi$, with missing coefficients set equal to zero. Let $\mathcal V(J)$ consist of the exponential polynomials with all frequencies in $J$, and let $\Pi_J$ retain just those terms whose frequencies belong to $J$. In particular,
\begin{equation}\label{eq:coeff}
 (gu)_\xi=c\,u_{\xi+\sigma}+b\,u_{\xi-h}+a\,u_{\xi-\alpha}.
\end{equation}
We use the elementary column argument behind the canonical criterion in \cite[Corollary~3.2]{CDKS}, now with prescribed opposite shifts. Related constructions from a single solution and corona equations appear in \cite[Theorem~3.8]{CDKS}.

\begin{lemma}\label{lem:column}
Let $-\lambda<k<\lambda$. Suppose
\begin{equation}\label{eq:column-gap}
 u\in\mathcal V([0,\lambda+k]),\qquad \Pi_{(k,\lambda)}(gu)=0 .
\end{equation}
Define
\begin{align}
 v(u)&=-e_{-\lambda}\Pi_{[\lambda,\infty)}(gu),\label{eq:v}\\
 X(u)&=\begin{pmatrix}u\\v(u)\end{pmatrix},\qquad Y_k(u)=e_{-k}G X(u).
 \label{eq:pair}
\end{align}
Then $X(u)\in(\APP^+)^2$ and $Y_k(u)\in(\APP^-)^2$. The constant coefficient of $Y_k(u)$ is
\begin{equation}\label{eq:edge}
 C_k(u)=\begin{pmatrix}u_{\lambda+k}\\(gu)_k\end{pmatrix}.
\end{equation}
If $u_-,u_+$ satisfy \eqref{eq:column-gap} for $k=-d,d$, respectively, and
$\det[C_{-d}(u_-),C_d(u_+)]=1$, put
\begin{equation}\label{eq:Phi}
 \Phi_+=[X(u_-),X(u_+)],\qquad
 \Phi_-=[Y_{-d}(u_-),Y_d(u_+)] .
\end{equation}
Then $\det\Phi_\pm=1$, $\Phi_\pm,\Phi_\pm^{-1}\in(\APP^\pm)^{2\times2}$, and
\begin{equation}\label{eq:constructed}
 G\Phi_+=\Phi_-\diag(e_{-d},e_d),\qquad
 G=\Phi_-\diag(e_{-d},e_d)\Phi_+^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
The second entry of $X(u)$ has only nonnegative frequencies. The two entries of $Y_k(u)$ are
\[
 e_{-\lambda-k}u,\qquad e_{-k}\Pi_{(-\infty,\lambda)}(gu).
\]
Condition \eqref{eq:column-gap} puts both spectra in $(-\infty,0]$ and gives \eqref{eq:edge}. Taking determinants in the first equality of \eqref{eq:constructed} gives $\det\Phi_+=\det\Phi_-$. This common polynomial has only frequency zero. On the negative side its constant coefficient is the determinant of the two constant columns, hence is one. The adjugates give inverses in the same half-algebras.
\end{proof}

\subsection{Two columns from an enlarged interval}

We have $0\le d\le\min(h,\gamma)$ and $d<\lambda$. Define
\begin{equation}\label{eq:discrete}
 \cA_d:\mathcal V([0,\lambda+d))\longrightarrow
             \mathcal V([d,\lambda)),\qquad
 \cA_d u=\Pi_{[d,\lambda)}(gu).
\end{equation}
The extra input frequencies and the deleted output frequencies affect only the two ends of each chain.

\begin{lemma}\label{lem:wide}
The map $\cA_d$ is onto. A solution for a single frequency on the right can be supported on one finite chain. For $d=0$ the map is bijective.
\end{lemma}

\begin{proof}
The interior rows $h\le \xi<\lambda$ still have the form \eqref{eq:internal}, because $\lambda+d\le L$. We now set $u$ equal to zero only on $[\lambda+d,L)$. The initial rows \eqref{eq:initial} have $d-h\le s<0$. In return coordinates this gives the two conditions
\[
 \text{prescribed initial value if }z\in[\gamma+d,q),\qquad
 \text{prescribed terminal zero if }Tz\in[h+d,q).
\]
We claim that no chain has both conditions. First ignore partition endpoints. A return interval to the right of $\gamma$ maps to the left of $h$. For $d=0$ the claim follows from \eqref{eq:match}. For $d>0$, a conflict could therefore occur only on $I_*=(\gamma-\dL,\gamma+\dR)$. By \eqref{eq:mirror} and \eqref{eq:balance}, on this interval
\[
 Tz=h+\dL-\dR+(z-\gamma).
\]
When $d=\dR$, the interval ends at $\gamma+d$. When $d=\dL$, its image ends at $h+d$. Either way, the two conditions cannot hold on the same chain away from the endpoints.

The set of conflicting starts is a finite union of left-closed, right-open intervals by Remark~\ref{rem:pointwise}. Since it has measure zero it is empty. Thus the finite system on each chain has at most one boundary condition. With one condition solve from that end, and with none choose the first value to be zero and solve forwards. For finitely many nonzero rows use zero on all other chains. When $d=0$ each chain has exactly one boundary condition, which gives uniqueness.
\end{proof}

Choose $f_1,f_2\in\mathcal V([0,\lambda+d))$ by solving
\begin{equation}\label{eq:sources}
 \cA_d f_1=e_{\lambda+d-\sigma},\qquad \cA_d f_2=e_d .
\end{equation}
The first frequency lies in $[d,\lambda)$ because $\sigma<\lambda$ and $d\le\gamma<\sigma$. Set
\begin{equation}\label{eq:u}
 u_1=e_{\lambda+d}-c f_1,\qquad u_2=f_2 .
\end{equation}
Only $c e_{\lambda+d-\sigma}$ in $g e_{\lambda+d}$ survives the output restriction in \eqref{eq:discrete}. Hence
\[
 \Pi_{[d,\lambda)}(g u_1)=0,\qquad
 \Pi_{[d,\lambda)}(g u_2)=e_d .
\]
Since neither $f_j$ has a term at $\lambda+d$, both $u_j$ satisfy \eqref{eq:column-gap} for $k=d$ and
\begin{equation}\label{eq:basis}
 C_d(u_1)=\begin{pmatrix}1\\0\end{pmatrix},\qquad C_d(u_2)=\begin{pmatrix}0\\1\end{pmatrix}.
\end{equation}

\begin{proposition}\label{prop:factors}
If $d=0$, take $u_-=u_1$ and $u_+=u_2$ in \eqref{eq:Phi}. This gives $G=\Phi_-\Phi_+^{-1}$ with $\det\Phi_\pm=1$ and constant coefficient $I_2$ in $\Phi_-$. In particular, writing $\cA=\cA_0$,
\[
 u_1=e_\lambda-c\,\cA^{-1}e_{\lambda-\sigma},\qquad
 u_2=\cA^{-1}e_0 .
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:column} to \eqref{eq:basis} with $d=0$.
\end{proof}

\subsection{The column at the left endpoint}

For $d>0$ the preceding construction supplies either standard basis vector at index $d$. We need one nonzero constant column at index $-d$. The half-open convention now determines which orbit to use.

\begin{lemma}\label{lem:edge}
Suppose $d>0$. There is a polynomial $u_-$ with
\begin{equation}\label{eq:edge-source}
 \begin{gathered}
 u_-\in\mathcal V([0,\lambda-\dR]),\qquad
 (u_-)_{\lambda-\dR}\ne0,\\
 \Pi_{[-\gamma,\lambda)}(g u_-)=e_{-\dL}.
 \end{gathered}
\end{equation}
Consequently $u_-$ satisfies \eqref{eq:column-gap} for $k=-d$ and $C_{-d}(u_-)\ne0$.
\end{lemma}

\begin{proof}
Put $z_*=\gamma-\dL$. The return map on $[0,q)$ is right-continuous in these coordinates, since the partition into translations uses left-closed, right-open intervals. The same holds for the return time. Taking the right limit along $I_*$ in \eqref{eq:mirror} gives
\[
 \tau(z_*)=K,\qquad Tz_*=q-(\gamma+\dR)=h-\dR .
\]
In particular, $z_*<\gamma$ and $Tz_*<h$. This is a free chain in the original problem. Its first frequency is $\sigma-\dL$, since the starting point has lift $-h-\dL$ and $\sigma>\gamma\ge\dL$. Its last frequency is
\[
 \iota(Tz_*)=\lambda-h+(h-\dR)=\lambda-\dR .
\]
All other frequencies of this chain are in $M=[0,\lambda-h)$. This description also covers a chain of length one.

Give the first frequency coefficient $1/c$, propagate by the homogeneous equations \eqref{eq:internal}, and set all coefficients on other chains equal to zero. The last coefficient is nonzero because all propagation factors are nonzero. The resulting polynomial $u_-$ satisfies $\Pi_{[0,\lambda)}(gu_-)=0$. To evaluate the missing rows, let $-\gamma\le\xi<0$. In \eqref{eq:coeff} only $c(u_-)_{\xi+\sigma}$ can contribute. The frequency $\xi+\sigma$ is the first point of the chain starting at $z=\gamma+\xi$, since $\iota(z)$ has lift $\xi-h$. Different starts give disjoint chains. Thus this coefficient of $gu_-$ is one at $\xi=-\dL$ and zero elsewhere in $[-\gamma,0)$. This proves \eqref{eq:edge-source}.

Since $d\le\dL,\dR$, the spectrum of $u_-$ lies in $[0,\lambda-d]$ and $\Pi_{(-d,\lambda)}(gu_-)=0$. The first entry of $C_{-d}(u_-)$ is nonzero when $d=\dR$, and the second is one when $d=\dL$.
\end{proof}

\begin{proposition}\label{prop:noncanonical}
Suppose $d>0$ and write $C_{-d}(u_-)=(A_1,A_2)^{\mathsf T}$ for the column in Lemma~\ref{lem:edge}. Choose
\begin{equation}\label{eq:completion}
 u_+=\begin{cases}
 A_1^{-1}u_2,&A_1\ne0,\\
 -A_2^{-1}u_1,&A_1=0 .
 \end{cases}
\end{equation}
Then \eqref{eq:Phi} gives the right $\APP$ factorization \eqref{eq:constructed}.
\end{proposition}

\begin{proof}
The two constant columns have determinant one by \eqref{eq:basis} and \eqref{eq:completion}. Lemma~\ref{lem:column} applies.
\end{proof}

\section{Partial indices and Toeplitz kernels}\label{sec:indices}

\subsection{Uniqueness in the uniform half-algebras}

The factors constructed in Section~\ref{sec:factors} are polynomials. For completeness, we give the comparison argument that identifies their indices among all factorizations in the larger algebras $\AP^\pm$.

\begin{lemma}\label{lem:unique}
If $G$ has two right $\AP$ factorizations with ordered indices $s_1\le s_2$ and $t_1\le t_2$, then $s_i=t_i$ for $i=1,2$.
\end{lemma}
\begin{proof}
Moving the exterior factors to opposite sides gives
\[
 \diag(e_{s_1},e_{s_2})U=V\diag(e_{t_1},e_{t_2}),
 \qquad U,U^{-1}\in(\AP^+)^{2\times2},\quad
 V,V^{-1}\in(\AP^-)^{2\times2}.
\]
If $s_i-t_j\ge\eta>0$, choose a nonzero Schwartz function $f$ whose Fourier transform has compact support in $(0,\eta)$. Then
\[
 U_{ij}f=V_{ij}e_{t_j-s_i}f\in H^2_+\cap H^2_-=\{0\}.
\]
Indeed, multiplication by a polynomial in $\APP^\pm$ preserves $H^2_\pm$, and uniform approximation gives the same property for $\AP^\pm$.

Suppose $s_1>t_1$. Taking $\eta=s_1-t_1$ gives a single $f$ for which both entries in the first column of $U$ annihilate $f$. Multiplying by $U^{-1}$ gives $f=0$. The inequality $s_2>t_2$ leads to the same contradiction on the second row by multiplication on the right by $U^{-1}$. Thus $s_i\le t_i$. Interchanging the factorizations proves the lemma.
\end{proof}

\subsection{The inverse and the shifted kernel}

For $1<p<\infty$ we use the Toeplitz product rule
\[
 T_{UV}=T_U T_V
 \quad\text{if } U\in(\AP^-)^{2\times2}
 \quad\text{or } V\in(\AP^+)^{2\times2}.
\]
In the first case $U$ preserves the negative subspace, so $P_+U(I-P_+)=0$. In the second case $V$ preserves the positive subspace. These invariances follow first for exponentials by translation of Fourier support and then by uniform approximation.

\begin{proposition}\label{cor:allp}
For $1<p<\infty$ and $t\ge0$,
\begin{equation}\label{eq:threshold}
 \ker T_{e_tG}\ne\{0\}\quad\Longleftrightarrow\quad t<d .
\end{equation}
For each $0\le t<d$ the kernels for all these $p$ contain a common infinite-dimensional space of Schwartz functions. For $d=0$ the factors in Proposition~\ref{prop:factors} give
\begin{equation}\label{eq:inverse}
 T_G^{-1}f=\Phi_+P_+(\Phi_-^{-1}f).
\end{equation}
\end{proposition}
\begin{proof}
Apply \eqref{eq:constructed} and the product rule to obtain
\begin{equation}\label{eq:operator-factor}
 T_{e_tG}=T_{\Phi_-}\diag(T_{e_{t-d}},T_{e_{t+d}})T_{\Phi_+^{-1}} .
\end{equation}
The outer operators have inverses $T_{\Phi_-^{-1}}$ and $T_{\Phi_+}$, respectively. This gives \eqref{eq:inverse} when $t=d=0$. For $t\ge d$, both diagonal entries act by multiplication by nonnegative-frequency exponentials and are injective.

Suppose $0\le t<d$. For every Schwartz function $f$ with $\widehat f\in C_c^\infty(0,d-t)$, let $F=\Phi_+(f,0)^{\mathsf T}$. Then $F$ is Schwartz with positive spectrum and
\[
 e_tG F=\Phi_-(e_{t-d}f,0)^{\mathsf T}
\]
has strictly negative spectrum. The choice of $F$ is independent of $p$ and the map $f\mapsto F$ is injective. This proves both assertions about the kernel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:H2} proves \eqref{eq:balance} and hence the selection rule in \eqref{eq:d}. Propositions~\ref{prop:factors} and \ref{prop:noncanonical} construct a right $\APP$ factorization with ordered indices $-d,d$. Lemma~\ref{lem:unique} identifies them as the partial $\AP$ indices. In particular a canonical $\APP$ factorization exists exactly when $d=0$. Taking $t=0$ in Proposition~\ref{cor:allp} proves the equivalence with invertibility for one or every $p$. Finally \eqref{eq:bounds} gives the equivalence with \eqref{eq:four}.
\end{proof}

\subsection{Two consequences of the construction}

The first consequence identifies the column in Lemma~\ref{lem:edge} up to a scalar. Suppose $d>0$ and a nonzero pair $(\phi_+,\phi_-)$ solves \eqref{eq:jump} with $\phi_+=e_d\psi_+$, $\psi_+\in(\APP^+)^2$ and $\phi_-\in(\APP^-)^2$. Then
\[
 \Phi_+^{-1}\psi_+
   =\diag(1,e_{-2d})\Phi_-^{-1}\phi_- .
\]
The first entry is constant and the second is zero by separation of frequencies. Thus $(\psi_+,\phi_-)$ is a common nonzero constant multiple of the first columns of $(\Phi_+,\Phi_-)$. This applies in particular to the pair obtained by removing $e_d$ from the positive side of the table solution in \cite[Theorem~4.6 and (5.1)--(5.2)]{CDS}. Each of these columns has a bounded analytic left inverse in its own half-plane, hence satisfies the corresponding corona condition. This also follows from \cite[Theorem~3.5]{CDKS}. The construction identifies and completes the distinguished column without requiring its corona bounds as input.

The second consequence gives a geometric interpretation of \eqref{eq:threshold}. In the Hilbert space case one can measure the set of surviving free initial values directly. For $d>0$ and $0\le t\le\min(h,\gamma)$, the extra Fourier equations for $\ker T_{e_tG}$ on $[-t,0)$ are
\begin{equation}\label{eq:extra}
 u(\xi+\lambda)=0,\qquad c\,u(\xi+\sigma)=0 .
\end{equation}
Here $u$ is the Fourier transform of the first component, as in Lemma~\ref{lem:eliminate}. The first equation removes the last $t$ units of $H_0$, and the second removes starts in $[\gamma-t,\gamma)$, since the circle coordinate of the start is $\xi-h$ modulo $L$. A zero value anywhere on a homogeneous chain forces all its values to vanish. Hence the free set becomes
\begin{align}
 \Free_t&=\{z\in[0,q):z<\gamma-t,\ Tz<h-t\}\notag\\
 &=\bigl[\gamma-\dL,\ \gamma-\dL+(d-t)_+\bigr).
 \label{eq:shrunk}
\end{align}
For the second equality use \eqref{eq:mirror} on $I_*$ and take right limits at left endpoints. The two upper bounds on $z$ there are $\gamma-t$ and $\gamma-\dL+\dR-t$. Thus $|\Free_t|=(d-t)_+$, even though the dimension of $L^2(\Free_t)$ is infinite whenever this length is positive.

\section{Examples at the two endpoints}\label{sec:examples}

Normalize $\lambda=1$ and write $\omega=1/\sqrt{2}$. In the examples below we specify $x,y,\alpha$ and recover $h=\alpha-y$ and $\sigma=x-h$. The only restriction on the coefficients is $abc\ne0$.

\subsection{A return to the left endpoint}

Take
\[
 x=\omega,\qquad y=2\omega-1,\qquad \alpha=\tfrac12 .
\]
Here $N=S_N=1$ and $2x-y=1$, so $r=0$. The extra inequality in \cite[(5.6)]{CDS} would require
\[
 F_{<}\left(\frac{1-\alpha}{y}\right)=1
 \le\frac{x-\alpha}{y}=\tfrac12 .
\]
Nevertheless $d=0$. One of the two columns in Proposition~\ref{prop:factors} can be read off from three successive points.

Indeed, $h=3/2-2\omega$ and $\gamma=3\omega-2$. For $-h\le s<0$, the representatives in $[0,L)$ of the next three points are
\[
 s+x,\qquad s+x-y,\qquad s+2x-y .
\]
The first two lie in $M$, on opposite sides of $y$. The third is $s+1\in H$. In particular the first interior equation uses $a$ and the second uses $c$. To solve $\cA u_2=e_0$, start at $s=-h$ and denote the successive coefficients by $p_1,p_2,p_3$. They satisfy
\[
 cp_1=1,\qquad bp_1+ap_2=0,\qquad bp_2+cp_3=0 .
\]
It follows that
\begin{equation}\label{eq:example-column}
 u_2=\frac1c e_\sigma-\frac{b}{ac}e_{\sigma-y}
          +\frac{b^2}{ac^2}e_{\sigma-y+x}.
\end{equation}
Direct multiplication gives $\Pi_{[0,1)}(g u_2)=e_0$. The last frequency in \eqref{eq:example-column} is $1-h$, the left endpoint of $H$.

\subsection{A return to the right endpoint and a nonzero index}

Keep $x=\omega$, but now take
\[
 y=\tfrac13,\qquad
 \alpha=\omega-\tfrac13+\varepsilon,\qquad
 0\le\varepsilon\le\tfrac25-\bigl(\omega-\tfrac13\bigr).
\]
Throughout this family $N=S_N=1$, $S_0=1$ and
\[
 \gamma=\omega-\tfrac23,\qquad h=\gamma+\varepsilon,\qquad
 q=2\gamma+\varepsilon,\qquad r=2\gamma .
\]
Indeed, $x$ lies strictly between $\alpha$ and $1$, whereas $x\le\alpha+y<1+y<2x$. At $\varepsilon=0$ we have $w_N=\alpha$, so the closed return is to the right endpoint $q$. The supplementary condition in \cite[(5.8)]{CDS} would give
\[
 F_{<}\left(\frac{1-\alpha+y}{x}\right)=1
 \le \frac1x-1=\sqrt{2}-1 .
\]
Both this example and the preceding one have $\alpha<2/3$, outside the region of \cite[Section~6]{CDS}.

In the whole family, \eqref{eq:dL} and \eqref{eq:dR} reduce to
\[
 \dL=\min\{\gamma,2\gamma,\tfrac13-\varepsilon\}=\gamma,
 \qquad
 \dR=\min\{\gamma+\varepsilon,\varepsilon,1-\omega\}=\varepsilon .
\]
Since $\varepsilon<\gamma$, the partial indices are $-\varepsilon,\varepsilon$. At zero the interval $I_*=(0,\gamma)$ ends at the cut. Its translation sends the left limit at $\gamma$ to $q$. For positive $\varepsilon$ the interval becomes $(0,\gamma+\varepsilon)$ and the free initial values occupy $(0,\varepsilon)$ up to endpoints. Thus the rotation and the integer table stay fixed while the kernel changes from zero to infinite dimension.

For $0<\varepsilon\le\tfrac25-(\omega-\tfrac13)$, the construction of Lemma~\ref{lem:edge} starts at $z_*=0$. The three frequencies on this chain are
\[
 \xi_1=x-q,\qquad \xi_2=x-q-y,\qquad
 \xi_3=2x-q-y=1-\varepsilon .
\]
Indeed $\xi_1\ge y$, $0\le\xi_2<y$, and $\xi_1,\xi_2$ lie in $M$ while $\xi_3\in H$. The polynomial
\[
 u_-=c^{-1}e_{\xi_1}-\frac{b}{ac}e_{\xi_2}
                  +\frac{b^2}{ac^2}e_{\xi_3}
\]
satisfies $\Pi_{[-\gamma,1)}(gu_-)=e_{-\gamma}$. Since $\varepsilon<\gamma$, we have $C_{-\varepsilon}(u_-)=(b^2/(ac^2),0)^{\mathsf T}$. Thus one may complete this column by solving only $\cA_\varepsilon f_2=e_\varepsilon$ and taking $u_+=(ac^2/b^2)f_2$.

\subsection{A return from one endpoint to the other}

For $x=1$ and $y=\alpha\in(0,1)$ irrational, we have $h=0$, $N=S_N=0$ and $r=0$. The path runs from $q$ to $0$. For $x=\alpha=\omega$ and $y=1-\omega$ we have $\gamma=0$, $N=0$, $S_N=1$ and $r=q$. The path runs from $0$ to $q$. In both cases there is no displacement that moves both endpoints into the interior. The chain equations are still uniquely solvable, by backward substitution in the first example and forward substitution in the second.

The excluded case $h=\gamma=0$ is different. There $q=0$ and there is no interval at which to cut the orbit. Likewise, if $\sigma+\alpha<\lambda$, both translated terms $u(s+x)$ and $u(s-y)$ can occur in the same equation. The single rotation used in \eqref{eq:internal} then no longer describes the finite interval problem.

\appendix
\section{The boundary model and formal verification}\label{sec:formal}

\subsection{The scalar projection}

We describe the analytic input to the proof to specify the Hardy spaces used in the formalization. For $1<p<\infty$, take $H^p_\pm$ to be the closures in $L^p(\R)$ of the Schwartz functions with Fourier support in the corresponding closed half-line. In the definition of $P_+$, the direct sum is topological. We recall a proof of this fact to explain how the scalar projection enters the argument independently of the matrix symbol.

Let $\mathcal S_\pm$ denote the two classes of Schwartz functions just described. Their sum is dense in $L^p$ and simultaneously dense in $L^p\cap L^2$ for the sum norm. To see this, first approximate in both norms by smooth compactly supported functions, using truncation and convolution. For a Schwartz function $f$ choose a smooth cutoff $\chi$ of compact support equal to one near zero and delete $\chi(n\xi)\widehat f(\xi)$ from its transform. The remaining transform splits smoothly at zero. The inverse transform of the deleted part is $O(n^{-1})$ uniformly, and integration by parts gives a bound $C/(1+|x|)$ independent of $n\ge1$, since the derivatives of the deleted transforms have uniformly bounded $L^1$ norms. Dominated convergence gives the asserted approximation.

For $u\in\mathcal S_+$ and $v\in\mathcal S_-$ consider the inequality
\begin{equation}\label{eq:scalar}
 \|u\|_p\le C_p\|u+v\|_p .
\end{equation}
At $p=2$ it holds with constant one by Plancherel. Since convolution on either half-line preserves that half-line, $u^2\in\mathcal S_+$ and $v^2\in\mathcal S_-$. Thus \eqref{eq:scalar} at $p$ gives
\[
 \|u\|_{2p}^2\le C_p\|u^2-v^2\|_p
 \le C_p\|u+v\|_{2p}\bigl(2\|u\|_{2p}+\|u+v\|_{2p}\bigr).
\]
This proves \eqref{eq:scalar} at $2p$, hence at every exponent $2^j$, $j\ge1$. Simultaneous approximation transfers the estimates to the orthogonal projection on $L^2$ restricted to $L^2\cap L^{2^j}$. Interpolation gives the intermediate exponents. More explicitly, for $2<p<q=2^j$ and $f\in L^2\cap L^p$, split $f$ at height $s>0$. With $P$ the orthogonal projection and $m$ Lebesgue measure, the two endpoint bounds give
\[
 m\{|Pf|>2s\}\le s^{-2}\int_{|f|>s}|f|^2
                 + C_q^q s^{-q}\int_{|f|\le s}|f|^q .
\]
Integration against $s^{p-1}\,ds$ gives a finite multiple of $\|f\|_p^p$, with denominators $p-2$ and $q-p$. Self-adjointness on $L^2$ and duality give \eqref{eq:scalar} for $1<p<2$.

The estimate and the triangle inequality bound both projections on the dense sum. They extend to complementary projections with ranges $H^p_\pm$. Equivalently, $f\in H^p_+$ if and only if $\widehat f$ vanishes as a distribution on $(-\infty,0)$. Indeed, $H^p_+$ annihilates $\mathcal S_-$ under the pairing $\int f\overline{v}$ by density and Plancherel. Conversely, vanishing on the open half-line implies annihilation of $\mathcal S_-$, since the transform of a member of $\mathcal S_-$ is flat at zero and can be approximated in the Schwartz topology by smooth functions compactly supported in $(-\infty,0)$. The negative component of $f$ then annihilates both $\mathcal S_-$ and $\mathcal S_+$ and so vanishes by density in the conjugate exponent. The other sign is analogous.

\subsection{Scope of the formalization}

The accompanying Lean~4 development uses Mathlib and the real-line boundary model above. The main statements are \texttt{CDS.manuscript} and \texttt{CDS.conjecture}. The latter uses the original frequency parameters. The development proves the scalar splitting for every real $p>1$, the finite interval reduction at $p=2$, the arithmetic criterion, existence of the polynomial factors, uniqueness of the ordered indices in the uniform half-algebras, and the shifted kernel criterion. The frequency variable of Mathlib is $\xi/(2\pi)$ in the convention of Section~\ref{sec:chains}.

The formal proof of solvability on the enlarged interval propagates a hypothetical unsolvable row to a contradiction with the return margins. Lemma~\ref{lem:wide} gives the equivalent argument by partitioning the chains. The proof of Theorem~\ref{thm:main} uses no prior factorization existence theorem. The formalization concerns the mathematical statements in this boundary model. It does not include a separate proof of the classical nontangential boundary value theorem for holomorphic Hardy spaces.

The verification files target Lean~4.34.0-rc1. The file \texttt{Check.lean} prints the public types and checks axiom dependencies. The project declarations use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The verification record includes kernel replay for all project modules. The comparison with the particular table solution in Section~\ref{sec:indices} is a mathematical consequence given here, outside the formal statements.

\section*{Declarations}

\textbf{Data and code availability.} The proofs in this article require no external datasets. The main results have been formalized in Lean~4 using Mathlib. The source code and instructions for reproducing the verification are available in the GitHub repository \url{https://github.com/renhu9120/toeplitz-trinomial-symbols}.

\textbf{Use of generative AI.} The author used OpenAI tools, including Codex, to search the literature, check mathematical arguments, and formalize the results in Lean. The author takes full responsibility for the mathematical arguments, the formalization, and the final text.

\end{document}